\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\X}{\mathscr X}
\newcommand{\ind}{\mathbf 1}
\newcommand{\NAE}{\mathrm{NAE}}
\newcommand{\LO}{\mathrm{LO}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\PCSP}{PCSP}
\DeclareMathOperator{\PMMSNP}{PMMSNP}
\setlist[enumerate]{topsep=4pt,itemsep=3pt}

\title{Circle configurations and the hardness of promise graph and hypergraph coloring}
\author{Yuwen Zhou\\[2pt] \normalsize University of British Columbia Okanagan\\
\normalsize\texttt{zhouyw07@student.ubc.ca}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
In 2017 Brakensiek and Guruswami conjectured that promise graph homomorphism is NP-hard for every non-bipartite source and loopless target admitting a homomorphism from the source.
At CCC 2016 they conjectured hardness of properly coloring a uniform hypergraph promised a strong coloring with one more color than its uniformity.
We prove both conjectures by a configuration theorem on the circle.
For any fixed finite configuration of distinct rational phases, the theorem gives a reduction whose satisfiable instances place every edge near a translate of the configuration and whose unsatisfiable instances have arbitrarily small independence ratio.
An antipodal pair gives hardness for every odd cycle against every fixed clique of size at least three.
A regular \(h\)-gon gives a strong \((h+1)\)-coloring and a rainbow \((h-1)\)-coloring of the same instance.
A circle coloring built from single-coordinate changes gives hardness of \(\PCSP(R,\NAE_h^{(d)})\) for every nonempty symmetric reconfigurable relation \(R\) with \(R\to\NAE_h^{(d)}\), and the monochromatic-clique dichotomy of Banakh, Barsukov, and Nakajima without the Rich \(2\)-to-\(1\) Conjecture.
For triples we obtain hardness of linearly ordered coloring for all fixed palettes \(3\le c\le d\).
The proof subtracts an average of translated distance functions to detect an independent set, then uses conditional mean zero and a finite Ramsey alignment argument to decode a Label Cover assignment.
\end{abstract}

\section{Introduction}

For finite relational structures \(A\to B\), the decision problem
\(\PCSP(A,B)\) accepts inputs \(X\) with a homomorphism \(X\to A\)
and rejects inputs \(X\) with \(X\nrightarrow B\). A homomorphism
preserves every relation. For graphs it sends each edge to an edge.
Taking \(A\) and \(B\) to be cliques gives approximate graph coloring.

For a hypergraph \(H\), let \(\alpha(H)\) be the maximum size of a set
containing no entire edge. A proper coloring partitions the vertices
into independent sets. A strong coloring gives distinct colors to all
vertices of each edge. A rainbow coloring requires every edge to see
every color of the specified palette. We use finite simple hypergraphs.
An edge of uniformity \(h\) is a set of \(h\) distinct vertices.

Write \(\T=\R/\Z\) and give it the distance
\(d_{\T}(a,b)=\min_{n\in\Z}|a-b-n|\), computed with real lifts.
The phase map in the following theorem is one map on the entire
vertex set. Only the translation and the ordering vary from edge to edge.

\begin{theorem}[Configuration theorem]\label{th:config}
Fix \(h\ge2\), distinct rational offsets \(u_0=0,u_1,\ldots,u_{h-1}\)
in \(\T\), a rational \(\rho>0\) such that
\[
                 2\rho<\min_{i\ne j}d_{\T}(u_i,u_j),
\]
and a real \(\delta>0\).
There is a deterministic polynomial-time reduction from \(3\mathrm{SAT}\)
to nonempty \(h\)-uniform hypergraphs \(H\) with these properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If the input is satisfiable, there is a map
\(\varphi:V(H)\to\T\). Every edge has an ordering
\(x_0,\ldots,x_{h-1}\) and a \(t\in\T\) for which
\[
             d_{\T}\bigl(\varphi(x_j),t+u_j\bigr)\le\rho
                         \qquad(0\le j<h).
\]
\item If the input is unsatisfiable, then
\(\alpha(H)<\delta|V(H)|\).
\end{enumerate}
The reduction outputs an explicit unweighted hypergraph. Its polynomial
degree and constants may depend on the fixed data.
\end{theorem}

\subsection{Coloring consequences}

The first two applications use equal half-open intervals of the circle.
For an odd cycle, their cyclic order matters. For a regular polygon,
two partitions of different widths read different colorings from the
same phase map.

\begin{corollary}[Odd cycles and graph homomorphisms]\label{cor:graph}
For every odd \(g\ge3\) and every \(0<\delta<1/3\), there is a
deterministic polynomial-time reduction from \(3\mathrm{SAT}\) to
nonempty graphs such that satisfiable instances map to \(C_g\) and
unsatisfiable instances have independence ratio less than \(\delta\).
Consequently \(\PCSP(C_g,K_c)\) is NP-hard for every \(c\ge3\).
More generally, \(\PCSP(A,B)\) is NP-hard for every pair of finite
loopless undirected graphs \(A\to B\) with \(A\) non-bipartite.
\end{corollary}

The last statement is Conjecture~1.2 of Brakensiek and Guruswami in
the April 2017 revision of ECCC TR16-183~\cite{bg-conj}.
The bound \(\delta<1/3\) keeps the two promises disjoint for every
\(C_g\). Indeed, write \(g=2k+1\). A uniform rotation of a fixed
independent \(k\)-set of \(C_g\) contains each vertex with probability
\(k/g\). Its preimage under \(X\to C_g\) has expected size
\(k|V(X)|/g\ge |V(X)|/3\).

\begin{corollary}[Strong and rainbow colorings]\label{cor:polygon}
For every \(h\ge3\) and \(\delta>0\), a deterministic polynomial-time
reduction from \(3\mathrm{SAT}\) produces an \(h\)-uniform hypergraph
with a strong \((h+1)\)-coloring and a rainbow \((h-1)\)-coloring
in the satisfiable case, and independence ratio below \(\delta\) in
the unsatisfiable case.

For all fixed \(k,c\ge2\) except \((k,c)=(2,2)\), it is NP-hard to
find a proper \(c\)-coloring of a \(k\)-uniform hypergraph promised
to be strongly \((k+1)\)-colorable. For \(k\ge3\) this also holds
under the rainbow \((k-1)\)-coloring promise and under both promises
together.
\end{corollary}

The strong-coloring assertion settles CCC 2016 Conjecture~1.2.
The rainbow boundary was posed separately in the table on
page~14:4 of the same paper~\cite{bg-color}.

For a palette of size \(d\), let \(\NAE_h^{(d)}\) be the relation
of nonconstant \(h\)-tuples. A relation is \emph{symmetric} if it is
closed under coordinate permutations. It is \emph{reconfigurable} if
any two of its tuples are joined inside the relation by a path whose
steps change one coordinate. We identify a relation with its
one-relation structure.

Write \(\mathcal F_k^{(c)}\) for the family consisting of a
monochromatic \(k\)-clique in each of \(c\) colors.
An arrow \(\mathcal F_k^{(c)}\to\mathcal F_\ell^{(d)}\) means that
a fixed map of palettes takes every coloring avoiding the first family
to a coloring avoiding the second. The corresponding
\(\PMMSNP\) problem accepts graphs admitting the first coloring and
rejects graphs admitting no second coloring~\cite{bbn}.

\begin{corollary}[Reconfigurable relations and monochromatic cliques]
\label{cor:clique}
Let \(R\subseteq A^h\) be a nonempty symmetric reconfigurable
relation on a finite set, where \(h\ge2\).
For every \(d\) with \(R\to\NAE_h^{(d)}\), the problem
\(\PCSP(R,\NAE_h^{(d)})\) is NP-hard.

Let \(c,d,k,\ell\) be positive integers with
\(\mathcal F_k^{(c)}\to\mathcal F_\ell^{(d)}\).
If \(\ell\ge c(k-1)\), then
\(\PMMSNP(\mathcal F_k^{(c)},\mathcal F_\ell^{(d)})\) is solvable in
polynomial time via affine integer programming.
If \(\ell<c(k-1)\), then it is NP-hard.
\end{corollary}

A linearly ordered coloring gives each edge a unique vertex of maximum
color. Let \(\LO_c\) denote the relation of triples with a unique
maximum on an ordered \(c\)-element palette.

\begin{corollary}[Linearly ordered triples]\label{cor:lo}
For every fixed \(3\le c\le d\), the problem
\(\PCSP(\LO_c,\LO_d)\) on \(3\)-uniform hypergraphs is NP-hard.
\end{corollary}

\subsection{Proof overview}

A point in a phase grid assigns one circle value to each possible answer
of a question tuple. An answer projection \(\pi\) lifts a phase vector
\(y\) to \(y\circ\pi\). We give this link length zero. Moving within
a grid costs the maximum change in any coordinate. A satisfying
assignment chooses a coordinate in every grid, compatibly with every
projection. Evaluating that coordinate gives a circle map that cannot
increase path length. Adding \(u\) to every coordinate adds \(u\) to
the evaluation. We can therefore test a configuration by looking for
one grid point \(w\) near whose prescribed translates the vertices
of an edge all lie.

The layered Label Cover framework with phase grids, list decoding,
and distributional alignment was introduced by OpenAI in item~106
for the independent-set gap on three-colorable graphs~\cite{indep}.
The accompanying scope document describes the Lean formalization of
that graph theorem~\cite{lean}.

Consider an independent set and let \(b\) be a truncated distance
function equal to one at its locations. At a selected location \(x\),
at least one of the translates of \(x\) must have bump value zero.
Otherwise the nearby selected vertices would form an edge. Thus the
difference between \(b(x)\) and the average of its translated values
is at least \(1/h\). Extend the bump to the torus before taking this
difference. The resulting function has integral zero on every diagonal
circle, including circles of product measure zero.

The sampled vertex combines several layers. Each layer contributes
independent rotation entries, multiplied by a coefficient in
\(\{0,1/m,\ldots,1\}\). These real rotation entries give a product
space even when answer projections identify many coordinates. Austin's
theorem approximates the function of the rotations by a function
depending on boundedly many entries. Their indices are answer lists.
If two lists from separated layer sets project to a common final
answer, they give compatible candidates on the two sides of a single
Label Cover test. Small Label Cover value makes such intersections rare.

The remaining issue is to assign a layer to every final answer. When
layer \(i\) has coefficient zero, we use the list for the other layers.
A final answer in that list must be assigned somewhere other than \(i\).
A finite Ramsey argument chooses a distribution on layer sets before
the lists are known. With high probability all these assignments can
be made at once. The proof uses the fact that a label occurring on
several lists has a point common to the intervals spanned by their
index sets. Two test points in a gap between indices control the
probability of rounding this point to the deleted index.

Give each chosen layer an auxiliary uniform phase. Each answer reads
the auxiliary phase of its assigned layer. Simultaneously translating
these phases translates every input coordinate, so the function of the
auxiliary phases has mean zero for each fixed choice of the rotations
and coefficients. A large mean square forces an influential layer.
A coefficient equal to one can absorb all the auxiliary phases.
This makes a zero-coefficient layer nearly uninfluential by the
assignment property. At a positive coefficient, decreasing the
coefficient by one level changes the function very little. The
geometric law on levels and a bound on the number of influential
layers make this second possibility rare as well. The mean square
bound passes to the grid and bounds the density of the independent set.

\subsection{Related work}

Hell and Ne\v{s}et\v{r}il classified the complexity of homomorphisms
to a fixed undirected graph. A loopless target gives a polynomial-time
problem when it is bipartite and an NP-complete problem otherwise
\cite{hell}. The approximate coloring problem goes back to Garey and
Johnson~\cite{garey}. Krokhin, Opr\v{s}al, Wrochna, and \v{Z}ivn\'y
observed that the graph promise conjecture is equivalent to hardness
for all odd cycles against all fixed cliques of size at least three
\cite{kowz}.

Khanna, Linial, and Safra proved hardness of four-coloring a
three-colorable graph~\cite{kls}. Guruswami and Khanna gave another
proof and obtained bounded-degree hardness~\cite{gk}. For
\(a\)-colorable inputs, \(a\ge3\), Brakensiek and Guruswami reached
\(2a-2\) colors~\cite{bg-color}. Bul\'in, Krokhin, and Opr\v{s}al
reached \(2a-1\), including five colors at \(a=3\)
\cite{bko,bbko}. Krokhin and Opr\v{s}al proved hardness against
\(K_3\) for every non-bipartite three-colorable source~\cite{ko}.
Wrochna and \v{Z}ivn\'y reached
\(\binom{a}{\lfloor a/2\rfloor}-1\) colors for \(a\ge4\).
Their topological method also gives hardness for square-free targets
and circular cliques of ratio strictly between two and four
\cite{wz,kowz}. Krokhin, Opr\v{s}al, Wrochna, and \v{Z}ivn\'y's
arc-graph reduction shows that hardness against all constant palettes
for one fixed clique source implies the same result for \(K_3\)
\cite[Theorem~1.8]{kowz}. Avvakumov, Filakovsk\'y, Opr\v{s}al,
Tasinato, and Wagner proved hardness against \(K_4\) for every
non-bipartite four-colorable source, settling the conjecture for
four-colorable targets~\cite{avv}.

Dinur, Mossel, and Regev obtained three-colorable completeness and
small independent sets from their fish-shaped Label Cover conjecture
\cite{dmr}. Under ordinary perfect-completeness \(d\)-to-\(1\)
hardness, Guruswami and Sandeep obtained the density gap with
\(2d\)-colorable completeness and constant-palette hardness with
three-colorable completeness~\cite{gs,kowz}. Fei, Minzer, and Wang
proved perfect-completeness \(4\)-to-\(1\) hardness. Their
Corollaries~1.7 and~1.9 give, respectively, constant-palette hardness
for three-colorable graphs and the density gap for eight-colorable
graphs~\cite{fmw}. OpenAI's ordinary perfect-completeness
\(2\)-to-\(1\) theorem also implies the constant-palette conclusion
by the preceding reductions~\cite{games,gs,kowz}. In the odd-cycle
versus clique formulation, these results leave odd \(g\ge5\) against
\(c\ge5\).

Braverman, Khot, Lifshitz, and Minzer derived the three-colorable
density gap from the Rich \(2\)-to-\(1\) Games Conjecture
\cite{bklm}. Banakh, Barsukov, and Nakajima observed that their
conditional Theorem~8 implies the full graph conjecture~\cite{bbn}.
Richness concerns the distribution at a fixed left question.
Braverman et al.\ require a uniform partition into pairs.
Banakh et al.\ require uniformity over the labeled two-to-one maps.
Ordinary two-to-one hardness specifies the fiber sizes
\cite[Definition~1.16]{bklm}\cite[Definition~27]{bbn}.

For strong colorings, Brakensiek and Guruswami proved two-color
hardness with \(\lceil3k/2\rceil\) strong colors for every \(k\ge3\),
and with \(k+1\) strong colors for \(k=3,4\)
\cite[Theorem~1.3]{bg-color}. Under their induced V Label Cover
conjecture, they obtained separate density gaps for
\(\lceil k+\sqrt{k}-1/2\rceil\) strong colors when \(k\ge2\), and
\(k-1\) rainbow colors when \(k\ge3\)
\cite[Theorem~1.2 and footnote~6]{bg-quest}.
Guruswami and Lee obtained small independent sets under an almost
balanced rainbow promise~\cite{gl}. Austrin, Bhangale, and Potukuchi
proved two-color hardness with \(k-2\lfloor\sqrt{k}\rfloor\)
rainbow colors in the range where this is a rainbow promise, and
settled the boundary \(k-1\) for \(k=4\)~\cite{abp}.
Guruswami and Sandeep extended boundary two-color hardness to
\(k=5,6\)~\cite{gs-rainbow}.

For triples, rainbow two-colorability is ordinary two-colorability.
Dinur, Regev, and Smyth proved hardness against every constant proper
palette under this promise~\cite{drs}. Also, pairing the colors of
a strong four-coloring gives a rainbow two-coloring. Thus the
\(k=3\) strong-coloring result of Brakensiek and Guruswami already
supplied both promises for two-color hardness. The original ECCC
abstract of Fei, Minzer, and Wang, posted September~14, 2026,
announced the density gap for ordinary two-colorable triples. It is
Corollary~1.10 of their full paper~\cite{fmw}.

Banakh, Barsukov, and Nakajima proved the two statements of
Corollary~\ref{cor:clique} under the Rich \(2\)-to-\(1\) Conjecture.
We use their LICS numbering. Theorems~5, 8, and~9 and Corollary~10
correspond to Theorems~1.5, 1.8, and~1.13 and Corollary~1.14 in
the second arXiv version~\cite{bbn}. Their Theorem~8 also gives
a conditional predecessor for simultaneous strong and rainbow
completeness. Take the product of the injective \(h\)-tuples on
\(h+1\) colors and the surjective \(h\)-tuples on \(h-1\) colors.
The first relation can change an injection using a spare color.
In the second, mark one position of each color. To move a mark
to the vacant position, write its color there and release its old
position. Swaps with the vacancy permute the marks arbitrarily.
After placing them as prescribed, set the unmarked entry to its
target value. Each move preserves surjectivity. The product
reconfigures one factor at a time. Projecting onto the second
factor and grouping its colors into two nonempty parts gives a
map to \(\NAE_h^{(2)}\). A coloring by the product gives exactly
the two promised colorings. The proof of their Claim~34 decodes
from a single edge-free set of measure at least \(1/d\) for the
fixed target palette \(d\)~\cite{bbn}.

For linearly ordered triples, Filakovsk\'y, Nakajima, Opr\v{s}al,
Tasinato, and Wagner proved hardness from three colors to four
\cite{fil}. Krokhin and Vagnozzi proved hardness from two to three
\cite{kv}. Nakajima and \v{Z}ivn\'y's palette reduction raises
both palettes by one~\cite[Theorem~5.6]{nz}. Banakh et al.\ state
the resulting adjacent-palette hardness for all \(c\ge2\) as
Theorem~9, citing the Krokhin--Vagnozzi preprint for the starting
case. Their Corollary~10 gives all \(3\le c\le d\) conditionally
\cite{bbn}. For uniformity at least four, Nakajima, Verwimp, Wrochna,
and \v{Z}ivn\'y proved hardness for all \(3\le c\le d\)~\cite{nvwz}.

\clearpage
\section{Label Cover and coordinate approximation}\label{sec:inputs}

Write \([n]=\{1,\ldots,n\}\). All product metrics are sup metrics.
Uniform measure on a real cube means product Lebesgue probability.
Uniform measure on a product of circles means product Haar probability.
Conditional expectations and \(L^2\) norms below use these laws.

\subsection{The source problem}

A Label Cover instance has finite question sets \(U,V\), nonempty
answer sets \(\Sigma_L,\Sigma_R\), and a nonempty explicit list
\(\mathcal C\) of test occurrences. Each occurrence \(e\) specifies
a left question \(p_e\), a right question \(q_e\), and a total map
\(P_e:\Sigma_L\to\Sigma_R\). Its value is
\[
 \val(\mathcal C)=
 \max_{\ell:U\to\Sigma_L,\;r':V\to\Sigma_R}
 \Pr_{e\in\mathcal C}\{P_e(\ell(p_e))=r'(q_e)\}.
\]
The law on occurrences is uniform. Occurrences with the same pair
of questions may have different projections.

\begin{theorem}[Perfect-completeness Label Cover]\label{th:lc}
For every fixed rational \(0<\sigma<1\), there are fixed finite
answer sets and a deterministic polynomial-time reduction from
\(3\mathrm{SAT}\) to explicit Label Cover instances as above.
Satisfiable formulas have value one. Unsatisfiable formulas have
value at most \(\sigma\).
\end{theorem}

This is the projection-game form of the PCP theorem with parallel
repetition~\cite{almss,raz}. A constant gap is amplified with a
fixed number of repetitions chosen for \(\sigma\). A product of
uniform occurrence lists is again an explicit uniform occurrence
list, and product projections are total. Perfect completeness is
preserved at each repetition. See also the quantitative treatment
of Dinur and Steurer and the total-projection formulation of Dinur,
Khot, Kindler, Minzer, and Safra~\cite{ds,dkkms}. The questions
unused by all occurrences can be discarded. No regularity or bound
on projection fibers will enter the proof.

\subsection{Two bounds on coordinate influences}

We use the following consequence of Austin's junta theorem. For
every \(L<\infty\) with \(L\ge0\) and every \(\tau>0\), there is
an integer \(J(L,\tau)\ge1\) with the following property. For any
\(n\) and any \(L\)-Lipschitz \(G:[0,1]^n\to[-1,1]\), there is
a coordinate set \(S\), \(|S|\le J(L,\tau)\), such that
\[
                \|G-\E[G\mid x_S]\|_2<\tau .
\]
Indeed, apply Austin's Theorem~1.1 in arXiv version~4 to the
uniform interval with modulus \(t\mapsto Lt\). Take the \(L^1\)
error below \(\tau^2/2\). The pointwise difference has absolute
value at most two, giving the stated \(L^2\) bound~\cite{austin}.
The quotient map from the cube to the product of circles preserves
uniform probability and is nonexpanding. The same approximation
therefore holds on a product of circles. A function of the selected
coordinates will be called a junta.

For \(H\in L^2(\T^n)\), let \(E_i\) average coordinate \(i\)
while retaining all others. Set
\[
                Q_i=1-E_i,\qquad D_i(H)=\|Q_iH\|_2 .
\]
Both \(E_i\) and \(Q_i\) are orthogonal projections. In particular,
changing a function by \(\eta\) in \(L^2\) changes \(D_i\) by at
most \(\eta\).

\begin{lemma}[Influence detection and count]\label{le:influence}
For every \(L<\infty\), \(L\ge0\), and \(\eps>0\), there are
\(\beta>0\) and \(K\ge1\) independent of \(n\) such that every
\(L\)-Lipschitz \(H:\T^n\to[-1,1]\) satisfies
\[
 \begin{aligned}
 \E H=0,\quad \E H^2>\eps
       &\quad\Longrightarrow\quad D_i(H)\ge\beta
                                    \text{ for some }i,\\
 \#\{i:D_i(H)\ge\beta/2\}&\le K .
 \end{aligned}
\]
\end{lemma}

\begin{proof}
Set \(J_0=J(L,\sqrt{\eps}/2)\). Choose a set \(S\) of at most
\(J_0\) coordinates so that \(G=\E[H\mid z_S]\) satisfies
\(\|H-G\|_2<\sqrt{\eps}/2\). If \(H\) has mean zero and
\(\|H\|_2>\sqrt{\eps}\), then \(G\) has mean zero and
\(\|G\|_2>\sqrt{\eps}/2\).

To bound this last norm, expand \(H\) using the commuting projections
\(E_i,Q_i\). For \(A\subseteq[n]\), put
\[
        H_A=\left(\prod_{i\in A}Q_i\right)
             \left(\prod_{i\notin A}E_i\right)H .
\]
Their sum is \(H\), since \(Q_i+E_i=1\). Two distinct summands
are orthogonal by averaging at a coordinate in their symmetric
difference. Conditioning on \(z_S\) retains exactly the summands
with \(A\subseteq S\). The constant summand vanishes. Consequently
\[
 \frac{\eps}{4}<\|G\|_2^2
 =\sum_{\varnothing\ne A\subseteq S}\|H_A\|_2^2
 \le\sum_{i\in S}\sum_{A\ni i}\|H_A\|_2^2
 =\sum_{i\in S}D_i(H)^2 .
\]
Take \(\beta=\sqrt{\eps/(4J_0)}\).

For the count, approximate \(H\) to error less than \(\beta/2\)
by a junta \(G'\) on at most \(K=J(L,\beta/2)\) coordinates.
Outside its coordinate set \(Q_iG'=0\), so
\(D_i(H)\le\|H-G'\|_2<\beta/2\). This part holds for every mean.
\end{proof}

\clearpage
\section{The reduction}\label{sec:reduction}

Fix the configuration and density in Theorem~\ref{th:config}.
The construction uses integers \(r\ge s\ge2\), \(m\ge1\), and \(P\ge1\).
Take \(P\) divisible by the denominators of all the offsets.
Other finite data are a rational number \(0<\lambda<1\) and a rational
probability law \(\mu\) on \(\binom{[r]}s\). The choices in
Section~\ref{sec:parameters} fix all these data before the input
formula is read. Put
\[
          D=mP,\qquad \Gamma=(D^{-1}\Z)/\Z .
\]
We describe the reduction on the output of Theorem~\ref{th:lc}.

\subsection{A space of phase assignments}

At layer \(i\in[r]\), form all question tuples and the corresponding
answer set
\[
         \mathbf q\in V^{i-1}\times U^{r-i},
       \qquad M_i=\Sigma_R^{\,i-1}\times\Sigma_L^{\,r-i}.
\]
Both products have \(r-1\) positions. Occurrences of the same question
at different positions remain separate positions. At adjacent layers
\(i,i+1\), take all pairs of question tuples that agree off position
\(i\). For each occurrence between their questions at position \(i\),
impose the map \(M_i\to M_{i+1}\) applying its projection at that
position and the identity elsewhere.

Place a separate copy of \(\Gamma^{M_i}\) at each question tuple of
layer \(i\). A grid point \(x\) is an assignment of a phase \(x_\kappa\)
to every answer \(\kappa\) of that tuple. Let \(\X\) be the disjoint
union of the grids. Define an undirected weighted link graph on \(\X\).
Within a grid, link each pair with length its sup circle distance.
For an imposed map \(\pi:M_i\to M_{i+1}\), link each point \(y\)
of its target grid to \(y\circ\pi\) of its source grid with length
zero. The direction of this pullback is opposite to the answer map.

Let \(\dist\) be shortest-path distance in the link graph, with value
infinity between components. It is an extended pseudometric.
Different grid points can have distance zero. For \(u\in\Gamma\),
let \(S_ux=x+u\mathbf1\) in each grid. Within-grid lengths are
translation invariant. On a projection link,
\[
                         (S_uy)\circ\pi=S_u(y\circ\pi).
\]
Thus \(S_u\) and its inverse take links to links of the same length.
Each \(S_u\) is an isometry of \(\dist\). We use the same notation
for arbitrary diagonal translations on a continuous product torus.

\subsection{Configuration tests}

Choose an integer \(q\ge h\) with \((h-1)/q<\delta\). Denote by
\(K_q^{(h)}\) the hypergraph of all \(h\)-subsets of \([q]\).
First test whether there exist \(w\in\X\) and \(i<j\) with
\begin{equation}\label{eq:fallback}
                \dist(S_{u_i}w,S_{u_j}w)\le2\rho.
\end{equation}
If so, output \(K_q^{(h)}\) and stop. We call this the fallback.
On the other branch, the closed balls of radius \(\rho\) about
the \(h\) translates of any one center are pairwise disjoint.

The vertices on this branch will have locations \(x_v\in\X\).
Declare a set of \(h\) distinct vertices to be an edge if it
has an ordering \(v_0,\ldots,v_{h-1}\) and a witness \(w\in\X\)
such that
\begin{equation}\label{eq:edge}
             \dist(x_{v_j},S_{u_j}w)\le\rho
                          \qquad(0\le j<h).
\end{equation}
Both tests range over the entire grid union. In particular, \(w\)
need not be the location of an output vertex. The order in
\eqref{eq:edge} is an existential witness for an unordered edge.

\subsection{The law of a vertex}

Sample \(r-1\) independent uniform occurrences \(e_1,\ldots,e_{r-1}\)
from \(\mathcal C\). Write their questions as \((p_i,q_i)\).
They determine the occurrence chain
\[
             \mathbf q_i=(q_1,\ldots,q_{i-1},p_i,\ldots,p_{r-1})
                         \qquad(i\in[r]).
\]
For \(i\le j\), let \(\pi_{ij}:M_i\to M_j\) be the composite of
the imposed maps along this chain. It acts at positions \(i\)
through \(j-1\). We use \(\pi_{ii}=\mathrm{id}\) and
\(\pi_{jk}\pi_{ij}=\pi_{ik}\).

Independently sample \(B\sim\mu\). In each layer \(j\in B\), draw
a coefficient \(t_j\) independently from the law
\begin{equation}\label{eq:law}
       \mathcal T_m=\{0,1/m,\ldots,1\},
       \qquad \Pr(t_j=k/m)=p_k=
           \frac{\lambda^k}{\sum_{v=0}^m\lambda^v}.
\end{equation}
Draw independent rotations \(\widehat\theta_{j,\ell}\) uniformly
from \(\{0,1/P,\ldots,(P-1)/P\}\), for \(j\in B,\ell\in M_j\).
These are real representatives in \([0,1)\). We multiply by the
coefficient before reducing modulo one.

It will be useful to use the same formula on other layer sets and
on real rotations. For nonempty \(I\subseteq[r]\), \(c=\min I\),
define the phase vector
\begin{equation}\label{eq:phasevector}
       X_I(t,\theta)_\kappa=
          \sum_{j\in I}t_j\theta_{j,\pi_{cj}(\kappa)}
                   \pmod 1,\qquad \kappa\in M_c .
\end{equation}
The location of the sampled outcome is \(X_B(t,\widehat\theta)\)
in the grid at \(\mathbf q_{\min B}\). Each summand has denominator
dividing \(mP\), so this is a point of the stated grid.

\begin{proposition}[Deterministic encoding]\label{pr:encoding}
For fixed parameters and alphabets the construction outputs a
nonempty finite simple \(h\)-uniform hypergraph in deterministic
polynomial time. In the sampling branch a uniform vertex has exactly
the law just specified, followed by a uniform choice among the copies
of its outcome.
\end{proposition}

\begin{proof}
Let \(N=|\mathcal C|\ge1\). Each of the \(N^{r-1}\) occurrence chains
has the same probability. Conditional on a chain, the probabilities
of all remaining elementary outcomes are rational. Their denominators
have a common multiple \(C_0\) independent of the instance. Indeed,
\(\mu\), the coefficient table, and the possible numbers of rotation
entries are fixed. For each conditional outcome of probability \(w\)
emit \(C_0w\) distinct vertices with its location. The count is
\(C_0\) per chain and \(C_0N^{r-1}\) overall. Uniform sampling now
has the required law, including when distinct outcomes have the same
location.

There are polynomially many question tuples and a constant number
of grid points per tuple. Enumerate the links and multiply their
lengths by \(D\). The weights are nonnegative integers at most \(D\).
A minimum finite distance is realized on a simple path, so its
integer representation has polynomial bit length. Exact all-pairs
shortest paths give the comparisons in both tests. More explicitly,
if \(\rho=p/n\) and \(a\) is a finite scaled distance, the tests are
\(na\le2pD\) and \(na\le pD\), respectively. An infinite distance
fails either comparison.

For the second test enumerate centers and ordered \(h\)-tuples of
distinct vertex indices. Store each successful edge once under its
sorted indices. This costs \(O(h|\X|\,|V(H)|^h)\) comparisons after
the distances are available. All loops here have polynomial total
cost for fixed \(r,h\) and alphabets.

There is even an edge in the sampling branch. Fix a chain and a
\(B\) of positive probability. Give its first layer coefficient one
and the remaining layers coefficient zero. In the first block one
may set all rotations equal to \(u_j\), for each \(j\), since their
denominators divide \(P\). These \(h\) positive-probability outcomes
have distinct constant locations and witness an edge about the zero
vector of that grid. The fallback also contains an edge.
\end{proof}

\clearpage
\section{Completeness and circle colorings}\label{sec:complete}

\begin{lemma}[Evaluation]\label{le:evaluation}
A labeling satisfying every occurrence rules out the fallback and
gives the phase map in Theorem~\ref{th:config}.
\end{lemma}

\begin{proof}
For a question tuple \(\mathbf q\), let \(\kappa_{\mathbf q}\) be the
product of its assigned answers. Define
\(\varphi(x)=x_{\kappa_{\mathbf q}}\) on its grid.
Evaluation is nonexpanding on within-grid links. If \(\pi\) is an
imposed map from \(\mathbf q\) to \(\mathbf q'\), satisfaction gives
\(\pi(\kappa_{\mathbf q})=\kappa_{\mathbf q'}\). Evaluations therefore
agree across the corresponding zero links. Along any path, the circle
distance between its endpoint evaluations is bounded by the sum of
its link lengths. Hence
\[
       d_\T(\varphi(x),\varphi(y))\le\dist(x,y),
        \qquad \varphi(S_u x)=\varphi(x)+u .
\]
At any \(w\), the distance between translates \(i,j\) is at least
\(d_\T(u_i,u_j)>2\rho\). This excludes \eqref{eq:fallback}.
Give vertex \(v\) the phase \(\varphi(x_v)\). For an edge with
witness \(w\), nonexpansion in \eqref{eq:edge} gives the required
inequalities with \(t=\varphi(w)\).
\end{proof}

\subsection{An antipodal pair}

Use \(C_g\) on \(\Z/g\Z\) with edges of difference \(\pm1\).
For two offsets \(0,1/2\), the two errors relative to a common
translate give an error at most \(2\rho\) in the displacement.

\begin{lemma}[Odd-cycle rounding]\label{le:odd}
Let \(g=2k+1\ge3\). Suppose a graph has a phase map under which
the displacement on every edge has circle distance at most \(1/(4g)\)
from \(1/2\). Then the graph maps to \(C_g\).
\end{lemma}

\begin{proof}
At a vertex with real phase lift \(u\), give the color
\[
                        k^{-1}\lfloor gu\rfloor\pmod g .
\]
Here \(k^{-1}=-2\bmod g\). Changing the lift adds a multiple of
\(g\) to the bin index. On an edge, choose the other lift \(v\)
so that
\[
                   g(v-u)\in[k+1/4,k+3/4].
\]
Writing \(\{gu\}\) for the fractional part gives
\[
        \lfloor gv\rfloor-\lfloor gu\rfloor
        =\lfloor\{gu\}+g(v-u)\rfloor\in\{k,k+1\}.
\]
The interval includes its endpoints, and the floor assigns a
boundary point to the bin starting there. Since \(k+1\equiv-k\bmod g\),
the colors differ by \(1\) or \(-1\).
\end{proof}

\begin{remark}
For \(g=3\), Open Mathematics Courses, Exercise~6.5, observes that
the three-bin completeness argument works for any antipodal
displacement cutoff strictly below \(1/6\)~\cite{course}.
For the configuration theorem the displacement cutoff is twice the
per-vertex radius. We use \(\rho=1/(8g)\).
\end{remark}

\subsection{A regular polygon}

\begin{lemma}[Two partitions of the circle]\label{le:polygon}
Use the offsets \(j/h\), \(0\le j<h\), with \(h\ge3\) and
\(0<\rho<1/(2h(h+1))\). On every hypergraph satisfying the phase
condition of Theorem~\ref{th:config}, the partitions into \(h+1\)
and \(h-1\) equal half-open bins give a strong and a rainbow
coloring, respectively.
\end{lemma}

\begin{proof}
The distance between any two distinct ideal phases on an edge is
at least \(1/h\). The corresponding actual phases have distance
at least \(1/h-2\rho>1/(h+1)\). A bin of width \(1/(h+1)\) cannot
contain two such points.

Choose a lift \(t\) of the translation on an edge and write its lifts
as \(t+j/h+e_j\), with \(|e_j|\le\rho\). Set \(e_h=e_0\) for the
next copy of the first vertex. Every successive gap lies in
\[
          [1/h-2\rho,\,1/h+2\rho]\ \subset\ (0,1/(h-1)).
\]
The positive lower bound gives cyclic order, including the gap
across the seam. If a lifted bin \([a,a+1/(h-1))\) were empty,
the last lift before \(a\) would be strictly less than \(a\) and
the next would be at least \(a+1/(h-1)\). The gap bound excludes
this. Both partitions use the original phase map on all vertices.
\end{proof}

\subsection{A path of legal tuples}

\begin{lemma}[Circle coloring for a relation]\label{le:path}
Suppose a symmetric relation \(R\subseteq C^h\) contains
\(a=(a_0,\ldots,a_{h-1})\) and a single-coordinate path in \(R\)
from \(a\) to \((a_1,\ldots,a_{h-1},a_0)\).
There are a rational \(0<\rho_*<1/(2h)\) and a map
\(\chi:\T\to C\) such that
\[
      \bigl(\chi(t+j/h+e_j)\bigr)_{0\le j<h}\in R
      \quad\text{whenever }t\in\T,\quad |e_j|\le\rho_* .
\]
Every nonempty symmetric reconfigurable relation has this property.
\end{lemma}

\begin{proof}
Write the path as \(a^0,\ldots,a^m\). Schedule its steps at
distinct increasing interior times of \([0,1/h)\). Let \(W(t)\)
be the current tuple, using the new value at a step. It equals
\(a^0\) near zero and \(a^m\) near \(1/h\). Extend it to the real
line by
\begin{equation}\label{eq:seam}
                 W_j(t+1/h)=W_{j+1}(t)\qquad(j\bmod h).
\end{equation}
At the seam \(1/h\), the new value of entry \(j\) is
\(a^0_{j+1}=a^m_j\), its value on the left. Rotation gives the
same equality at every seam. After \(h\) intervals each entry
returns to its original position. The extension is periodic with
period one. Set \(\chi(t)=W_0(t)\). Then
\(\chi(t+j/h)=W_j(t)\).

If there are steps, their times repeat with period \(1/h\).
Choose \(2\rho_*\) smaller than \(1/h\) and smaller than the
minimum spacing of successive step times, including the spacing
across a seam. A rational choice exists. With no steps, just take
\(2\rho_*<1/h\). A closed interval \([t-\rho_*,t+\rho_*]\)
meets at most one step. If it meets one, the tuples on its two
sides belong to \(R\) by symmetry and differ in one coordinate.
Sampling entry \(j\) at an arbitrary \(t+e_j\) therefore produces
one of these two tuples. This includes sampling exactly at the
step. If the interval meets none, it gives \(W(t)\).
Equation~\eqref{eq:seam} identifies the sampled entries with
\(\chi(t+j/h+e_j)\). Finally, symmetry puts the rotation of any
\(a\in R\) in \(R\), and reconfigurability supplies the path.
\end{proof}

\begin{lemma}[Merging colors on triples]\label{le:merge}
A strong four-coloring of a \(3\)-uniform hypergraph gives an
\(\LO_3\)-coloring.
\end{lemma}

\begin{proof}
Send \(0,1,2,3\), respectively, to \(0,0,1,2\). A triple containing
strong color \(3\) has a unique maximum of \(2\). A triple omitting
it has strong colors \(0,1,2\) and a unique maximum of \(1\).
\end{proof}

\clearpage
\section{Soundness I. From an independent set to lists}\label{sec:lists}

The soundness framework of OpenAI~\cite{indep} turns functions on
tuple tori into lists of Label Cover answers and tests their coordinate
influences. We give the argument for configuration edges, using
diagonal integration and lists for subchains of one fixed size.

Fix the Label Cover instance and a nonempty independent set
\(\mathcal A\) in the sampling branch. The choice of \(\mathcal A\)
precedes every random choice in the analysis. Its set of locations
is \(A=\{x_v:v\in\mathcal A\}\subseteq\X\). The vertex set retains
multiplicities throughout. Only \(A\) forgets them.

\subsection{A function with zero integral on each diagonal circle}

\begin{lemma}[Translated bump]\label{le:bump}
Put \(L=2/\rho\). There is a function \(f:\X\to[-1,1]\) constant
on zero links such that \(f(x)\ge1/h\) for every \(x\in A\).
On the grid at each tuple \(\mathbf q\) it has an \(L\)-Lipschitz
extension \(F_{\mathbf q}:\T^{M_i}\to[-1,1]\) satisfying
\begin{equation}\label{eq:diagonal}
                \int_\T F_{\mathbf q}(S_v y)\,dv=0
                       \qquad(y\in\T^{M_i}).
\end{equation}
Along any chain, write \(F_i=F_{\mathbf q_i}\). For \(i\le j\),
\begin{equation}\label{eq:compat}
            |F_i(y\circ\pi_{ij})-F_j(y)|\le 2L/D
                            \qquad(y\in\T^{M_j}).
\end{equation}
\end{lemma}

\begin{proof}
On the whole grid union define
\[
 b(x)=\bigl(1-\dist(x,A)/\rho\bigr)_+,\qquad
 f(x)=b(x)-\frac1h\sum_{j=0}^{h-1} b(S_{u_j}x).
\]
Take \(b=0\) at infinite distance. Suppose \(x\in A\) and every
summand \(b(S_{u_j}x)\) is positive. For each \(j\), choose
\(y_j\in A\) with \(\dist(y_j,S_{u_j}x)<\rho\).
Failure of \eqref{eq:fallback} makes the closed radius-\(\rho\)
balls at this center disjoint. Thus the \(y_j\) are distinct.
Choose one selected vertex at each. These \(h\) vertices form an
edge by \eqref{eq:edge} with \(w=x\). This contradicts independence.
At least one summand is zero. Since \(b(x)=1\) and the other summands
are at most one, \(f(x)\ge1/h\).

On a component meeting \(A\), distance to \(A\) is \(1\)-Lipschitz
for the path pseudometric. On a component disjoint from \(A\),
\(b\) is constant. A within-grid link bounds path distance from
above by sup circle distance. It follows that \(b\) restricted to
a grid is \(1/\rho\)-Lipschitz. Points at zero distance have equal
values under \(b\), as do their simultaneous translates. Hence
\(f\) agrees across zero links.

At the tuple \(\mathbf q\), extend the bump by the McShane formula
and clip to the interval \([0,1]\)~\cite{mcshane}. Explicitly, with
\(G_{\mathbf q}\) denoting this tuple's grid, let
\[
 B_{\mathbf q}(y)=
 \min\left\{1,\ \min_{x\in G_{\mathbf q}}
                \bigl(b(x)+\rho^{-1}d_\infty(x,y)\bigr)\right\}.
\]
Every term is nonnegative. The inner minimum is \(1/\rho\)-Lipschitz.
At a grid point \(y\), every term is at least \(b(y)\) and the term
\(x=y\) gives equality. The outer minimum preserves this value and
the Lipschitz bound. Now put
\[
          F_{\mathbf q}(y)=B_{\mathbf q}(y)-
                 \frac1h\sum_{j=0}^{h-1}B_{\mathbf q}(S_{u_j}y).
\]
Every required shift preserves the grid, so \(F_{\mathbf q}\)
extends \(f\). Its two terms take values in \([0,1]\) and each has
Lipschitz constant at most \(1/\rho\). On the diagonal circle
\(S_v y\), the integral of each translated bump equals the integral
of the first bump by \(v\mapsto v+u_j\). This gives
\eqref{eq:diagonal} at every \(y\).

Finally, round \(y\in\T^{M_j}\) to a grid point \(y'\) at sup
distance at most \(1/D\). Pullback preserves this upper bound.
The grid points \(y'\) and \(y'\circ\pi_{ij}\) are joined by a
sequence of zero links, so \(f\) agrees at the two endpoints.
The two rounding errors give \eqref{eq:compat}, independently of
the length of the composite.
\end{proof}

\subsection{Lists on a subchain}

The only subchains that will need lists have \(s-1\) layers.
They are the possible results of deleting one layer from a sampled
\(s\)-set. Fix \(\gamma>0\). For \(I\in\binom{[r]}{s-1}\) and a
fixed coefficient vector \(t\in\mathcal T_m^I\), consider
\begin{equation}\label{eq:junction}
        G_{I,t}(\theta)=F_{\min I}\bigl(X_I(t,\theta)\bigr),
        \qquad \theta\in\prod_{j\in I}[0,1]^{M_j}.
\end{equation}
The rotation entries now have continuous product law.
In one coordinate of \(X_I\), each block contributes one scalar
multiplied by a number in \([0,1]\). Hence changing the whole
rotation array by sup distance \(\eta\) changes the phase vector
by at most \((s-1)\eta\) in circle sup distance. This holds for
all projection maps, including those with large fibers.
The function \(G_{I,t}\) is therefore \((s-1)L\)-Lipschitz.

\begin{lemma}[Local choice of lists]\label{le:lists}
For each fixed chain and each \(I\in\binom{[r]}{s-1}\), there are
sets \(S_I^j\subseteq M_j\), \(j\in I\), with
\begin{equation}\label{eq:listsize}
           \sum_{j\in I}|S_I^j|\le d,\qquad
           d=J((s-1)L,\gamma)(m+1)^{s-1}.
\end{equation}
For every \(t\in\mathcal T_m^I\) there is a junta \(g_{I,t}\) on
entries \((j,\ell)\) with \(\ell\in S_I^j\) such that
\(\|G_{I,t}-g_{I,t}\|_2<\gamma\).
The lists depend only on the tuples in \(I\), their fixed functions,
and the projections between them.
\end{lemma}

\begin{proof}
Apply the junta bound of Section~\ref{sec:inputs} to
\eqref{eq:junction} at every coefficient vector. Order the scalar
coordinates once and for all. Among the sets of size at most
\(J((s-1)L,\gamma)\) whose coordinate conditional expectation has
error less than \(\gamma\), choose the first in a fixed ordering.
Use that conditional expectation as \(g_{I,t}\). Union the chosen
indices within each block over the \((m+1)^{s-1}\) vectors \(t\).
This proves the bound and the simultaneous approximation. The
choice rule uses only the data defining \eqref{eq:junction}.
It is part of the analysis and need not be run by the reduction.
\end{proof}

Project the lists to the answer set at the last layer:
\begin{equation}\label{eq:terminal}
                    A_I=\bigcup_{j\in I}\pi_{jr}(S_I^j)
                           \ \subseteq M_r .
\end{equation}
Each \(A_I\) has size at most \(d\). The projection in this formula
can use occurrences outside \(I\). We decode from the selected
coordinates \emph{before} this terminal projection.

\begin{lemma}[Decoding separated lists]\label{le:decode}
If \(\val(\mathcal C)\le\sigma\) and \(I,J\in\binom{[r]}{s-1}\)
satisfy \(\max I<\min J\), then
\[
                \Pr_{\rm chain}(A_I\cap A_J\ne\varnothing)
                          \le d^2\sigma .
\]
\end{lemma}

\begin{proof}
Put \(k=\max I\), and condition on all occurrences except \(e_k\).
Each tuple in \(I\) has left question \(p_k\) at position \(k\).
Its remaining entries are fixed. All projections internal to that
subchain use occurrences with indices below \(k\).
The left list rule consequently depends on \(e_k\) only through
\(p_k\). On \(J\), position \(k\) already has right question \(q_k\)
and all internal projections avoid \(e_k\). Its list rule depends on
\(e_k\) only through \(q_k\). The family of functions
\(F_{\mathbf q}\) was fixed for the entire instance in
Lemma~\ref{le:bump}. Looking up a function at a tuple respects these
dependencies even for different occurrences with the same own question.

On each side collect the entries at position \(k\) of all its selected
answers. This gives at most \(d\) left candidates as a function of
the left question and at most \(d\) right candidates as a function
of the right question. Order and pad the lists to length \(d\)
with arbitrary answers, allowing an initially empty list. For each
pair of list indices, reading those entries at all own questions
defines one labeling of the original instance.

If the terminal lists intersect, two selected product answers have
equal terminal images. At position \(k\), the left answer was acted
on by exactly \(P_{e_k}\), and the right answer was unchanged. Thus
one of the \(d^2\) labelings satisfies \(e_k\). Conditional on the
background this occurrence still has its original uniform law. Each
labeling satisfies it with probability at most \(\sigma\). A union
bound and then averaging over the background prove the claim.
\end{proof}

\clearpage
\section{Soundness II. Finite distributional alignment}\label{sec:align}

For \(B\in\binom{[r]}s\) we seek a map \(a:M_r\to B\) such that
\begin{equation}\label{eq:align}
           a(A_{B\setminus\{i\}})\subseteq B\setminus\{i\}
                                  \qquad(i\in B).
\end{equation}
In fact, \eqref{eq:align} is equivalent to the absence of a label
common to all \(s\) deletion lists. For each label, one may assign
any index whose deletion list omits it. Disjointness on separated
subchains does not itself give this condition on a prescribed \(B\).
For example, with \(s=3\) the same label can occur on all three
pairs of a triple without occurring on two separated pairs.
The distribution in the next lemma works for every list family.

\begin{lemma}[Distributional alignment for deletions]\label{le:align}
For integers \(s\ge2,d\ge1\) and every \(\eta>0\), there exist
\(r\ge s\) and a rational probability law \(\mu\) on
\(\binom{[r]}s\) with the following property. Let \(M\) be any set.
For every \(I\in\binom{[r]}{s-1}\) give a list \(A_I\subseteq M\)
of size at most \(d\). Assume
\[
           A_I\cap A_J=\varnothing\quad\text{if }\max I<\min J .
\]
With probability at least \(1-\eta\) over \(B\sim\mu\), a map
\(a:M\to B\) satisfying \eqref{eq:align} exists.
\end{lemma}

\begin{proof}
We may assume \(0<\eta<1\) by decreasing it. Order the entries in
each list. A pattern consists of the occupied slots in these ordered
lists and the equivalence relation recording equality of their
labels. For a fixed \(r\) the number of allowed patterns is finite.
Patterns can be realized using their equivalence classes as labels.
Both the hypothesis and the desired conclusion depend only on the
pattern.

For a fixed pattern and an appearing label \(x\), define an index
\[
                    p(x)=\max\{\min I:x\in A_I\}.
\]
Every occurrence \(x\in A_I\) satisfies
\begin{equation}\label{eq:hull}
                         \min I\le p(x)\le\max I.
\end{equation}
The lower bound follows from the definition. If the upper bound
failed, a list attaining the maximum would be strictly to the right
of \(I\) and would share \(x\) with it. This proves the upper bound.
We will round this one index in the same way for every occurrence
of \(x\).

\smallskip
\noindent\emph{A good set for any distribution of patterns.}
Choose an integer \(n\) with \(sd/n<\eta/4\).
By the finite Ramsey theorem take \(r\) large enough that every
coloring of the \(s\)-subsets of \([r]\) in at most \((n+1)^{sd}\)
colors has a homogeneous set of size \(2s-1\)~\cite{ramsey}.
This choice precedes the distribution of patterns.

Now give the allowed patterns any probability distribution \(\nu\).
For an \(s\)-set \(U=\{v_1<\cdots<v_s\}\), form \(sd\) numbers,
one for each \(j\in[s]\) and \(b\in[d]\). With
\(I=U\setminus\{v_j\}\), the number is
\begin{equation}\label{eq:cdf}
       \Pr_\nu\{\,\text{slot }b\text{ of }A_I
                  \text{ is occupied by }x\text{ with }p(x)\le v_j\,\}.
\end{equation}
Here \(p(x)\) is computed on the whole pattern on \([r]\).
Color \(U\) by the vector of the integer parts of \(n\) times these
numbers. There are at most \((n+1)^{sd}\) colors.

In a homogeneous set of size \(2s-1\), write the points in order as
\[
                b_1<c_1<b_2<c_2<\cdots<c_{s-1}<b_s,
                   \qquad B=\{b_1,\ldots,b_s\}.
\]
Use \(c_1,\ldots,c_{s-1}\) as boundaries. Round \(p\) to \(b_j\)
when \(c_{j-1}<p\le c_j\), with \(c_0=-\infty,c_s=+\infty\).
For each pattern, assign every appearing label by this rounding and
send absent labels anywhere in \(B\).

Consider \(I=B\setminus\{b_j\}\). If \(j=1\) or \(s\),
\eqref{eq:hull} prevents any label of \(A_I\) from rounding to
\(b_j\). For \(1<j<s\), the two points \(c_{j-1},c_j\) occupy the
same rank when inserted separately into \(I\). The \(s\)-sets
\(I\cup\{c_{j-1}\}\) and \(I\cup\{c_j\}\) have the same Ramsey
color. For any fixed slot of \(A_I\), subtract its probabilities
in \eqref{eq:cdf} at the two thresholds. Both events concern the
very same slot in the same random pattern, and the first event
is contained in the second. Their difference is exactly the
probability that the slot is occupied and its label rounds to
\(b_j\). Homogeneity bounds this difference by \(1/n\).
A union bound over \(s\) deletions and at most \(d\) slots gives
\begin{equation}\label{eq:mixed}
            \Pr_\nu\{B\text{ admits no assignment}\}
                       \le sd/n<\eta/4.
\end{equation}
The set \(B\) here may depend on \(\nu\).

\smallskip
\noindent\emph{One rational law for all patterns.}
Let \(N_0\) be the number of allowed patterns. Start each at weight
one. At each round, normalize the current weights to a probability
law and choose a set \(B\) by \eqref{eq:mixed}. Double the weight
of every pattern for which that set admits no assignment. The total
weight increases by a factor at most \(1+\eta/4\). If a particular
pattern fails in \(m_C\) of \(T\) rounds, its own weight is
\(2^{m_C}\). It follows that
\[
       \frac{m_C}{T}\le
       \frac{\log N_0}{T\log 2}+
       \frac{\log(1+\eta/4)}{\log 2}.
\]
The second term is less than \(\eta/2\). Choose \(T\) to make the
first term less than \(\eta/2\). Give each of the \(T\) chosen sets
mass \(1/T\), adding masses for repetitions. This rational law has
failure probability less than \(\eta\) for every pattern. Every
actual list family induces such a pattern, and assignments transfer
back to its labels.
\end{proof}

Call a chain and \(B\) \emph{aligned} when \eqref{eq:align} holds
for their terminal lists. Apply Lemma~\ref{le:align} with
\(\eta=\eps\). For a chain whose separated lists are all disjoint,
the conditional failure probability over \(B\) is at most \(\eps\).
There are at most \(4^r\) ordered pairs of subsets of \([r]\).
Lemma~\ref{le:decode} and the union bound give
\begin{equation}\label{eq:bad}
       \Pr_{\mathrm{chain},B}\{\text{unaligned}\}
                      \le 4^rd^2\sigma+\eps .
\end{equation}
The order of the choices matters here. The single law \(\mu\)
belongs to the reduction. The lists belong to the independent set.
An assignment for an aligned pair can be fixed before sampling any
coefficients or rotations.

\clearpage
\section{Soundness III. The coefficient test}\label{sec:coeff}

Fix an aligned chain and \(B\), and choose an assignment
\(a:M_r\to B\) as in \eqref{eq:align}. Put \(b=\min B\).
Write \(\theta\) for independent uniform real rotation entries
in \([0,1)\). Let \(z=(z_i)_{i\in B}\) consist of independent Haar
phases, independent of all rotations and coefficients. Define
\begin{equation}\label{eq:H}
 \begin{split}
        Y(t,\theta,z)_\kappa
           &=z_{a(\pi_{br}(\kappa))}+X_B(t,\theta)_\kappa
                                \pmod 1,\qquad \kappa\in M_b,\\
        H(t,\theta;z)&=F_b\bigl(Y(t,\theta,z)\bigr).
 \end{split}
\end{equation}
The auxiliary phase depends on the terminal answer. Thus coordinates
in different grids whose answers have the same terminal image will
read the same auxiliary phase.

\begin{lemma}[Conditional mean zero]\label{le:zero}
For every fixed \(t,\theta\), the function \(z\mapsto H(t,\theta;z)\)
is \(L\)-Lipschitz, has absolute value at most one, and satisfies
\(\E_z H(t,\theta;z)=0\).
\end{lemma}

\begin{proof}
Each coordinate of \(Y\) reads one \(z_i\) with coefficient one.
Thus \(Y\) is nonexpanding in \(z\) and
\(Y(t,\theta,z+v\mathbf1)=S_vY(t,\theta,z)\). With \(t,\theta\)
fixed, Haar invariance and \eqref{eq:diagonal} give
\[
 \E_z H(t,\theta;z)
 =\int_\T \E_z F_b(Y(t,\theta,z+v\mathbf1))\,dv
 =\E_z\int_\T F_b(S_vY(t,\theta,z))\,dv=0.
\]
The range and Lipschitz bounds follow from those of \(F_b\).
The identity also covers the all-zero coefficient vector.
\end{proof}

Take \(\beta,K\) from Lemma~\ref{le:influence} at \(L,\eps\).
In this section assume
\begin{equation}\label{eq:bounds}
 \begin{gathered}
        L/m<\beta/2,\qquad \lambda K<\eps,\qquad
        (1-p_m)^s<\eps,\\
        s(2\gamma)^2/\beta^2<\eps,\qquad
        2L/D<\gamma,\qquad 2Ls/P<\eps .
 \end{gathered}
\end{equation}
For fixed \(t,\theta\), let
\[
      V(t,\theta)=\E_z H(t,\theta;z)^2,\qquad
      D_i(t,\theta)=\|Q_i H(t,\theta;\cdot)\|_{L^2(z)} .
\]
Applying Lemma~\ref{le:influence} pointwise in \(t,\theta\) gives
\begin{align}
       V(t,\theta)>\eps &\ \Longrightarrow\
                     D_i(t,\theta)\ge\beta\text{ for some }i\in B,
                                      \label{eq:detect}\\
       \#\{i\in B:D_i(t,\theta)\ge\beta/2\}&\le K .
                                      \label{eq:count}
\end{align}
The count holds for all coefficient vectors. Its bound was fixed
independently of \(s\).

\subsection{Deleting a zero coefficient}

Call a coefficient \emph{full} when it equals one and let
\(\mathcal F\) be the event that at least one coefficient is full.
By independence, \(\Pr(\mathcal F^c)=(1-p_m)^s\).

\begin{lemma}\label{le:delete}
Fix \(t\in\mathcal F\) and \(i\in B\) with \(t_i=0\). Then
\[
                         \E_\theta D_i(t,\theta)^2<(2\gamma)^2 .
\]
\end{lemma}

\begin{proof}
Choose \(j\in B\) with \(t_j=1\). Then \(j\ne i\).
Put \(I=B\setminus\{i\}\) and \(c=\min I\). In the rotation array
on \(I\), modify only block \(j\) by setting
\begin{equation}\label{eq:absorb}
       \theta'_{j,\ell}
       =\bigl\{\theta_{j,\ell}+z_{a(\pi_{jr}(\ell))}\bigr\},
                              \qquad \ell\in M_j .
\end{equation}
Here braces mean the representative in \([0,1)\) of a sum modulo
one. Conditional on \(z\), these are fixed translations of the
individual uniform coordinates. The joint rotation law remains
product uniform, including when several entries receive the same
shift.

Let \(y=X_I(t|_I,\theta')\). Composition of the projections gives
for every \(\kappa\in M_b\)
\[
                      y_{\pi_{bc}(\kappa)}=Y(t,\theta,z)_\kappa .
\]
Indeed, the deleted term has coefficient zero. In the translated
block, the added phase is
\(z_{a(\pi_{jr}\pi_{bj}(\kappa))}=z_{a(\pi_{br}(\kappa))}\).
The integer removed by taking the representative in \eqref{eq:absorb}
disappears in the phase sum because \(t_j=1\).
Consequently \eqref{eq:compat} gives the pointwise bound
\[
      |H(t,\theta;z)-G_{I,t|_I}(\theta')|
                    =|F_b(y\circ\pi_{bc})-F_c(y)|
                    \le 2L/D <\gamma .
\]
This also treats deletion of the minimum of \(B\).

Take the junta \(g_{I,t|_I}\) from Lemma~\ref{le:lists}.
Preservation of the rotation law at every fixed \(z\) gives
\[
       \|G_{I,t|_I}(\theta')-g_{I,t|_I}(\theta')\|_{L^2(\theta,z)}
                       <\gamma .
\]
Only entries in block \(j\) can introduce dependence on \(z\) into
this junta. Each such selected entry \(\ell\) has
\(\pi_{jr}(\ell)\in A_I\), hence \(a(\pi_{jr}(\ell))\in I\) by
alignment. Therefore \(g_{I,t|_I}(\theta')\) is independent of
\(z_i\). Apply \(Q_i\), acting on \(z_i\) in the joint product space.
It kills this junta and has norm at most one. We obtain
\[
  \bigl(\E_\theta D_i(t,\theta)^2\bigr)^{1/2}
       =\|Q_iH\|_{L^2(\theta,z)}
       \le\|H-g_{I,t|_I}(\theta')\|_{L^2(\theta,z)}<2\gamma .
\]
\end{proof}

For each fixed \(t\in\mathcal F\), Markov's inequality and a union
bound over its zero coefficients now apply. After averaging in \(t\),
\begin{equation}\label{eq:zeroevent}
 \Pr\{\mathcal F,\ \exists i\in B:\ t_i=0,\ D_i(t,\theta)\ge\beta\}
                         \le s(2\gamma)^2/\beta^2<\eps .
\end{equation}

\subsection{Lowering a positive coefficient}

\begin{lemma}\label{le:lower}
Under the product laws on \(t,\theta\),
\[
       \Pr\{\exists i\in B:\ t_i>0,\ D_i(t,\theta)\ge\beta\}
                             \le\lambda K .
\]
\end{lemma}

\begin{proof}
Fix \(i\), the array \(\theta\), and the other coefficients. At level
\(t_i=k/m\), denote \(H(t,\theta;\cdot)\) by \(H_k\) and its
\(i\)-influence by \(d_k\). Moving down one level changes each phase
coordinate by distance at most \(1/m\), since each rotation is in
\([0,1)\). Hence
\[
       |d_k-d_{k-1}|
        \le\|Q_i(H_k-H_{k-1})\|_2
        \le L/m<\beta/2\qquad(1\le k\le m).
\]
If \(d_k\ge\beta\), the preceding level has \(d_{k-1}\ge\beta/2\).
Its probability is \(p_{k-1}=p_k/\lambda\). It follows that
\[
       \sum_{k=1}^m p_k\ind_{\{d_k\ge\beta\}}
       \le \lambda\sum_{k=0}^{m-1}p_k\ind_{\{d_k\ge\beta/2\}}
       \le \lambda\sum_{k=0}^{m}p_k\ind_{\{d_k\ge\beta/2\}}.
\]
Average over the fixed data, use the union bound over \(i\), and
apply \eqref{eq:count}. The right side becomes at most
\(\lambda\E\,\#\{i:D_i(t,\theta)\ge\beta/2\}\le\lambda K\).
Lowering the only full coefficient is allowed because
\eqref{eq:count} holds at the resulting vector as well.
\end{proof}

\subsection{Absorption and the discrete law}

\begin{proposition}[Mean square on an aligned pair]\label{pr:square}
Under \eqref{eq:bounds}, for every aligned chain and \(B\),
\[
             \E_{t,\widehat\theta}
                 F_b\bigl(X_B(t,\widehat\theta)\bigr)^2<6\eps .
\]
\end{proposition}

\begin{proof}
By \eqref{eq:detect}, if \(V(t,\theta)>\eps\), then one of three
events occurs. There is no full coefficient, a zero coefficient is
influential in the presence of a full one, or a positive coefficient
is influential. Their probabilities are bounded by
\((1-p_m)^s\), \(s(2\gamma)^2/\beta^2\), and \(\lambda K\),
respectively, by \eqref{eq:zeroevent} and Lemma~\ref{le:lower}.
All three are less than \(\eps\). Since \(0\le V\le1\),
\begin{equation}\label{eq:auxsquare}
                 \E_{t,\theta,z}H(t,\theta;z)^2
                 =\E_{t,\theta}V(t,\theta)
                 \le\eps+\Pr\{V>\eps\}<4\eps .
\end{equation}

To remove \(z\), fix \(t\in\mathcal F\) and choose any one full
block \(j\). Translate its rotations by \eqref{eq:absorb}, now
retaining all blocks. The same coordinate computation gives
\(X_B(t,\theta')=Y(t,\theta,z)\). The conditional rotation law is
unchanged for each \(z\), so
\[
       \E_{\theta,z}H(t,\theta;z)^2
                 =\E_{\theta}F_b\bigl(X_B(t,\theta)\bigr)^2
                                 \qquad(t\in\mathcal F).
\]
Multiply by the probability of each such \(t\) and sum. The resulting
contribution to the unshifted square is below \(4\eps\) by
\eqref{eq:auxsquare}. On \(\mathcal F^c\) the square is at most one,
which adds less than \(\eps\).

Finally couple the discrete rotations by
\(\widehat\theta_{j,\ell}=\lfloor P\theta_{j,\ell}\rfloor/P\).
They have exactly the independent uniform law of the construction.
Each phase coordinate in \eqref{eq:phasevector} moves by at most
\(s/P\). Since \(|F_b|\le1\), the difference of the two squared
function values is at most
\[
                 2L\,d_\infty(X_B(t,\theta),X_B(t,\widehat\theta))
                      \le 2Ls/P<\eps .
\]
Adding these contributions proves the proposition.
\end{proof}

\clearpage
\section{Parameters and proof of the configuration theorem}
\label{sec:parameters}

First fix \(L=2/\rho\) and a rational \(\eps>0\) such that
\[
                         (6h^2+2)\eps<\min\{\delta,1\}.
\]
The following order places the source alphabets after the list size
and the number of layers.
\begin{enumerate}
\item Take \(\beta,K\) from Lemma~\ref{le:influence} for \(L,\eps\).
Choose \(m\) with \(L/m<\beta/2\), then rational \(0<\lambda<1\)
with \(\lambda K<\eps\). Equation~\eqref{eq:law} now fixes
\(p_m>0\).
\item Choose \(s\ge2\) with \((1-p_m)^s<\eps\). Choose
\(\gamma>0\) with \(s(2\gamma)^2/\beta^2<\eps\). Take a positive
multiple \(P\) of the offset denominators large enough that
\[
              2L/(mP)<\gamma,\qquad 2Ls/P<\eps .
\]
Set \(D=mP\). This gives all of \eqref{eq:bounds}.
\item Fix the integer \(d\) in \eqref{eq:listsize}. Apply
Lemma~\ref{le:align} with \(s,d,\eta=\eps\) to obtain \(r,\mu\).
Choose rational \(0<\sigma<1\) such that \(4^rd^2\sigma<\eps\).
Only now take the alphabets of Theorem~\ref{th:lc}.
\item Use any \(q\ge h\) with \((h-1)/q<\delta\) for the fallback.
\end{enumerate}

Every object used to construct the output is a fixed integer or
a finite rational table, apart from the input Label Cover instance.
In particular, the law \(\mu\) is independent of the terminal answer
set and of the independent set later considered. The real functions,
conditional expectations, and decoding maps occur only in the proof.
For each fixed real \(\delta>0\) the strict inequalities above can
be met with finite construction data.

\begin{proof}[Proof of Theorem~\ref{th:config}]
Apply Theorem~\ref{th:lc} at the chosen \(\sigma\), then use
Section~\ref{sec:reduction}. Proposition~\ref{pr:encoding} gives a
deterministic polynomial-time reduction in the binary input length.
In the satisfiable case, Lemma~\ref{le:evaluation} gives the phase
map and excludes the fallback.

Suppose the input is unsatisfiable. The fallback has independence
number \(h-1\), hence independence ratio less than \(\delta\).
On the sampling branch, fix a nonempty independent set \(\mathcal A\).
For every output vertex \(v\), with \(F\) the function on its
location's grid, Lemma~\ref{le:bump} gives
\begin{equation}\label{eq:indicator}
                     \ind_{\mathcal A}(v)\le h^2 F(x_v)^2 .
\end{equation}
Indeed, a selected vertex has grid value at least \(1/h\). At an
unselected vertex the inequality holds also when a different copy
at the same location was selected.

On an aligned pair, Proposition~\ref{pr:square} bounds the expected
right side of \eqref{eq:indicator} by \(6h^2\eps\). On an unaligned
pair bound the indicator itself by one. By \eqref{eq:bad} and the
choice of \(\sigma\), the probability of the latter event is less
than \(2\eps\). The vertex law is uniform by
Proposition~\ref{pr:encoding}. Thus
\[
       \frac{|\mathcal A|}{|V(H)|}
        =\Pr\{v\in\mathcal A\}
        <6h^2\eps+2\eps<\delta .
\]
The empty independent set satisfies the strict inequality as well.
Taking the maximum over independent sets proves soundness.
\end{proof}

\section{Proofs of the coloring corollaries}\label{sec:applications}

\subsection{Graphs}

\begin{proof}[Proof of Corollary~\ref{cor:graph}]
In Theorem~\ref{th:config} take \(h=2\), offsets \(0,1/2\), and
\(\rho=1/(8g)\). On every satisfiable edge, subtracting the two
phases introduces error at most \(2\rho=1/(4g)\) relative to the
half-turn. Lemma~\ref{le:odd} gives a homomorphism to \(C_g\).
The unsatisfiable bound is the density assertion of the theorem.

Every odd cycle maps to \(K_3\), hence to \(K_c\) for \(c\ge3\).
Take \(0<\delta<\min\{1/3,1/c\}\). A proper \(c\)-coloring would
have an independent class of density at least \(1/c\). This proves
the odd-cycle versus clique gap and hardness of finding such a
coloring under the odd-cycle promise, by checking the output of
a proposed polynomial-time algorithm.

For general \(A\to B\) as in the corollary, some component of \(A\)
contains an odd cycle \(C_g\). Choose
\(0<\delta<\min\{1/3,1/|V(B)|\}\). In the satisfiable case compose
\(X\to C_g\to A\). A homomorphism \(X\to B\) in the unsatisfiable
case would have an independent fiber of density at least
\(1/|V(B)|\), since \(B\) is loopless. This is impossible.

For completeness, the other finite undirected templates give
polynomial-time problems. A loop at the target permits constant
acceptance. A loop in the source forces a target loop. For a
bipartite source with an edge, \(K_2\to A\to B\). Testing
bipartiteness separates the promises. For a nonempty edgeless
source, accept the edgeless inputs. For the empty source, accept
only the empty input.
\end{proof}

\begin{remark}[Circular chromatic number]\label{re:circular}
The circular clique \(K_{p/q}\) joins residues modulo \(p\) whose
cyclic distance is at least \(q\), where \(p\ge2q\).
For \(p=2k+1,q=k\) its steps are precisely \(\pm k\), so it is
isomorphic to \(C_{2k+1}\). Given \(\xi>0\), take \(1/k\le\xi\).
Corollary~\ref{cor:graph} then gives hardness of distinguishing
\(\chi_c(X)\le2+\xi\) from independence ratio below any fixed
\(0<\delta<\min\{1/3,1/(2+\xi)\}\). Indeed, \(q\) consecutive
residues are independent in \(K_{p/q}\), so a uniformly translated
such interval pulls back under any circular coloring to an
independent set of expected density \(q/p\). Taking the supremum
over admissible circular colorings gives independence ratio at least
\(1/\chi_c(X)\) for graphs with an edge. Edgeless graphs have
independence ratio one.
\end{remark}

\subsection{Strong, rainbow, and linearly ordered colorings}

\begin{proof}[Proof of Corollary~\ref{cor:polygon}]
Use the regular configuration \(u_j=j/h\) and rational
\(0<\rho<1/(2h(h+1))\). Lemma~\ref{le:polygon} reads both
colorings from the map supplied by Theorem~\ref{th:config}.
For \(k=h\ge3\), take \(\delta<1/c\). The rainbow colors can be
grouped into two nonempty parts to give a proper two-coloring, so
the search problem on the simultaneous promise has a solution for
every \(c\ge2\). A proper \(c\)-coloring on an unsatisfiable input
would have an independent color class of density at least \(1/c\).
Testing a returned coloring on every edge therefore distinguishes
the cases. Hardness on instances satisfying both promises gives
hardness under each promise separately. For \(k=2,c\ge3\), strong
three-colorability is ordinary three-colorability. This is the
case \(g=3\) of Corollary~\ref{cor:graph}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lo}]
Take \(h=3\) in Corollary~\ref{cor:polygon} and \(\delta<1/d\).
In the satisfiable case, Lemma~\ref{le:merge} gives an
\(\LO_3\)-coloring. An increasing inclusion into the \(c\)-element
palette preserves unique maxima. In the unsatisfiable case, each
class of an \(\LO_d\)-coloring would be independent, as a
monochromatic triple has three maxima. Its largest class would
have density at least \(1/d\).
\end{proof}

\subsection{Reconfiguration and monochromatic cliques}

\begin{proof}[Proof of Corollary~\ref{cor:clique}]
For the first assertion choose the regular \(h\)-gon and the radius
of Lemma~\ref{le:path} for \(R\). Apply Theorem~\ref{th:config}
with \(\delta<1/d\). Make the output a relational structure by
including every ordering of every hyperedge as a tuple of its
\(h\)-ary relation. In the satisfiable case give vertex \(v\) the
color \(\chi(\varphi(v))\). Lemma~\ref{le:path} puts the edge tuple
in \(R\) in its witnessing order. Symmetry gives membership in every
order. In the unsatisfiable case any homomorphism to \(\NAE_h^{(d)}\)
would give a proper \(d\)-coloring, contrary to the density bound.

For the second assertion, use the finite relations in the
monochromatic-clique equivalence of Banakh, Barsukov, and Nakajima,
Lemma~6~\cite{bbn}. Its source \(R_{k:\ell}^{(c)}\) consists of the
length-\(\ell\) words on \(c\) colors in which each multiplicity is
at most \(k-1\). Its target \(R_{\ell:\ell}^{(d)}\) is
\(\NAE_\ell^{(d)}\). The palette map from the containment
hypothesis sends source words to target words. Indeed, a legal word
colors an \(\ell\)-clique without a monochromatic \(k\)-clique, so
its recoloring cannot make the whole clique monochromatic.
Containment implies \(k\le\ell\), since otherwise a monochromatic
\(\ell\)-clique would itself contradict containment.

Suppose first that \(\ell<c(k-1)\). Then \(k\ge2\) and
\(\ell\ge2\). Give each color \(k-1\) distinguishable slots.
The legal words are precisely the projections to colors of injections
of the \(\ell\) positions into the \(c(k-1)\) slots. There is at
least one injection and at least one spare slot. To reach a prescribed
injection, fix the positions in turn. If another position occupies
the desired slot, move that occupant to a vacant slot. Move the
current position into its desired slot if necessary. Every
previously fixed position occupies its own distinct target, so
these moves preserve it. Projecting the sequence to colors and
omitting repetitions gives a single-coordinate path of legal words.
The relation is symmetric and reconfigurable. Thus the first
assertion gives the hard finite PCSP used in the proof of
Theorem~23 of Banakh et al.~\cite{bbn}.

For these particular hard instances one can also see the transfer
to graphs directly. This verifies the direction of the equivalence
needed for hardness without a sparsification theorem. Use the circle
coloring for \(R_{k:\ell}^{(c)}\) just obtained from
Lemma~\ref{le:path}, with tolerance \(\rho_*\). Run the configuration
reduction with regular \(\ell\)-gon offsets and a positive rational
radius \(\rho\) satisfying \(2\rho<\rho_*\) and \(6\rho<1/\ell\).
On the same vertices form the graph joining two vertices whenever
they lie in a common hyperedge.

In the satisfiable case consider any \(k\)-clique in this graph.
Fix the phase \(t\) of one vertex. Each other phase is within
\(2\rho\) of \(t+j/\ell\) for some nonzero \(j\bmod\ell\), by
applying the phase condition to a hyperedge shared with the fixed
vertex. These assigned indices are distinct. Two vertices assigned
the same index would be at distance at most \(4\rho\), whereas
sharing any hyperedge gives distance at least \(1/\ell-2\rho>4\rho\).
Include the fixed vertex at index zero and fill unused indices by
their ideal phases. Lemma~\ref{le:path} sends the resulting
\(\ell\)-tuple into \(R_{k:\ell}^{(c)}\). Thus the \(k\)-clique
cannot be monochromatic. The coloring used on the graph is the
single map \(\chi\circ\varphi\). In the unsatisfiable case, every
hyperedge is an \(\ell\)-clique in the graph. A \(d\)-coloring
avoiding monochromatic \(\ell\)-cliques would therefore be a proper
\(d\)-coloring of the hypergraph. Choosing \(\delta<1/d\) excludes
it. The graph construction is deterministic and polynomial.

Finally suppose \(\ell\ge c(k-1)\). We spell out the affine integer
argument of Banakh et al., Theorem~22~\cite{bbn}. In their relational
formulation an input may contain loops, and a looped vertex carries a
monochromatic image of every clique; reject such inputs first. On a
simple graph, enumerate all \(\ell\)-cliques, which takes polynomial time for
fixed \(\ell\). A source coloring gives a legal source word on each
such clique. If \(\ell>c(k-1)\), no such word exists. Accept exactly
when there are no \(\ell\)-cliques. The same test works when the
target relation is empty, since a graph avoiding all \(\ell\)-cliques
has a target coloring and containment excludes any \(\ell\)-clique
in a yes instance.

It remains to treat \(\ell=c(k-1)\) with nonempty target relation.
Then \(d\ge2\) and \(0<k-1<\ell\), using \(k\le\ell\).
Every source word uses each color exactly \(k-1\) times. Introduce
one integer variable per vertex and impose
\[
                         \sum_{v\in Q}z_v=k-1
                         \qquad\text{for every \(\ell\)-clique }Q .
\]
A source coloring gives a solution by taking the indicator of one
fixed color. In any integer solution, each clique has a positive
entry since the sum is positive. It also has a nonpositive entry
since the sum is strictly below \(\ell\). The two sign classes give
a target coloring. Thus testing integer feasibility separates the
promises. This is a system of linear equations over the integers,
whose feasibility is decidable in polynomial time by integer normal
form. This proves the tractable side, including equality.
\end{proof}

\section*{Use of AI}
The proof presented in this paper was developed through an interactive
dialogue with GPT-6.2 Astra (OpenAI) and Claude Opus 5.5 (Anthropic).
The author used them to explore multiple possible proof strategies and
directions, and the AI generated the initial draft under the author's
guidance. The author then critically examined the generated proof,
verified each step for correctness and rigor, and revised it where
necessary. The author takes full responsibility for the final content.

\end{document}